\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.13in,top=1.02in,bottom=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfauthor={Eric Dwares},pdftitle={The covering number C(16,7,3)}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\ind}[1]{[\,#1\,]}
\title{The covering number $C(16,7,3)$}
\author{Eric Dwares}
\date{21 December 2026\quad$\cdot$\quad Version 1.0}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
    {\LARGE\@title\par}\medskip
    {\large\@author\par}\smallskip
    {\small\@date\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle
\renewcommand{\abstractname}{\normalsize Abstract}
\begin{abstract}
\normalsize
We give a computer-assisted proof that $C(16,7,3)=24$. A covering with
23 blocks would have fifteen points of degree ten and one of degree
eleven. We classify the
links at degree-ten points by the number of partners they meet just
three times. By considering two links at a time we show that, up to
relabeling, there is only one candidate for the pair multiplicities.
We give certificates of unsatisfiability for the residual
completion problems. A rank
bound then forces a partition
of six points into parts of size four or five, which is impossible.
\end{abstract}
\section{The problem}
A \emph{covering} is a family of $k$-subsets of a $v$-set in which every
$t$-subset occurs at least once. Its members are called blocks. Write
$C(v,k,t)$ for the minimum number of blocks. The recorded bounds for
$(16,7,3)$ are 23 and 24~\cite{table}. The upper bound is due to
R.~Belic, who submitted the construction in January 1998~\cite{table,belic}.
\begin{theorem}\label{th}
$C(16,7,3)=24$.
\end{theorem}
In the following construction each string denotes one
block, with $\mathrm{A},\ldots,\mathrm{G}$ representing $10,\ldots,16$.
\begin{center}
\begin{tabular}{@{}*{4}{c}@{}}
\texttt{12368AE} & \texttt{1389BCF} & \texttt{23569DG} & \texttt{346CDEF}\\
\texttt{12467BF} & \texttt{1479ACE} & \texttt{2357ACF} & \texttt{35679BE}\\
\texttt{12478EG} & \texttt{15678BG} & \texttt{2458BCE} & \texttt{3ABDEFG}\\
\texttt{12569CD} & \texttt{15ABDEF} & \texttt{249ABDG} & \texttt{45689AF}\\
\texttt{134578D} & \texttt{178ACDG} & \texttt{2789DEF} & \texttt{569CEFG}\\
\texttt{13789FG} & \texttt{234BCFG} & \texttt{34569AG} & \texttt{678ABCD}\\
\end{tabular}
\end{center}
Taking the union of the triples in these blocks gives all $\binom{16}{3}=560$
triples. It remains to exclude a family of 23 blocks, since any smaller
covering can be enlarged to that size.

Suppose such a family exists. We allow repeated blocks throughout the
exclusion. Write $d(x)$ for the degree of $x$ and $\lambda(x,y)$ for the
number of blocks containing both points. Each meeting of $x,y$ supplies
five of the fourteen possible third points. Thus $\lambda(x,y)\ge3$.
When equality holds, exactly one third point occurs twice and all others
occur once. We call $xy$ a \emph{low~pair}.

\paragraph{Related work.}
Gippini Requeijo~\cite{gippini} classifies minimum-degree links and
uses certified satisfiability computations to exclude extensions.
Krug~\cite{krug} uses a forced matching and a case analysis by symmetry
to determine $C(12,6,4)$. Here we count link fillings independently
of the catalog, then examine two links at a time. Section~6 rules out five meetings
between two points of degree ten. Section~7 uses the six points that
meet the degree-eleven point five times to reach a contradiction.

\newpage
\section{Links and degrees}
The \emph{link} of $x$ consists of the blocks through $x$ with $x$ deleted.
Its rows are six-sets covering the pairs of the other fifteen points.
The support $X_i$ of neighbor $i$ is the set of rows containing $i$.
Thus the fifteen supports intersect pairwise and $|X_i|=\lambda(x,i)$.
A support of size three is called low.

The known value $C(15,6,2)=10$~\cite{pair} gives $d(x)\ge10$ at
every point of any covering. Counting incidences with its $b$ blocks gives
\[
 7b=\sum_x d(x)\ge16\cdot10,\qquad
 b\ge\left\lceil\frac{160}{7}\right\rceil=23.
\]
We also derive the degree bound directly below.

We generate link patterns as follows. A pattern is a multiset of ten
binary rows on the columns specified so far. Begin with ten empty
rows. To insert a column of weight $k$, split every row type of
multiplicity $m$ into $a$ copies with a one and $m-a$ with a zero.
Try all choices with $\sum a=k$. Sort the rows and identify patterns
under permutations of equal-weight columns. Every extension of a
representative occurs this way, since its rows of each type give
exactly such a split.

Reject a row with more than six entries or two disjoint supports.
For a low support $S$ also require
\[
       \sum_{T\ne S} (|S\cap T|-1)\le 1,
\]
where the sum runs over the other columns. Indeed the three rows
of $S$ provide fifteen places for fourteen companions. The summands
are nonnegative, so this test applies to partial patterns.

\begin{lemma}\label{degrees}
Fifteen points have degree ten and one point $h$ has degree eleven.
\end{lemma}
\begin{proof}
On the low columns alone the enumeration gives
\[
\begin{array}{c|rrrrrrrr}
\text{Low columns}&1&2&3&4&5&6&7&8\\\hline
\text{Patterns}&1&2&4&8&8&7&3&0 .
\end{array}
\]
Deletion excludes larger families. A nine-row link has 54 entries,
so at least six columns are low. Its low pattern occurs in the table
after adjoining an empty row. Delete one empty row wherever possible
and fill the other columns with supports of size at least four.
Try them in nondecreasing mask order, allowing repetitions, with the
same tests and final row sums six. Neither six nor seven lows admits
a filling. Repeating rows would extend any shorter link to nine.
Thus all degrees are at least ten and their sum is $23\cdot7=161$.
\end{proof}

Call a degree-ten point a \emph{minimum}. Its number $t(x)$ of low
partners satisfies
\begin{equation}\label{balance}
t(x)=\sum_{i\ne x}(\lambda(x,i)-4)_+,
\qquad u_+=\max(u,0),
\end{equation}
since the pair counts sum to $60$.

\newpage
\section{Classifying the first link}
At a minimum, the same filling test on ten rows gives no link with
seven lows and two fillings with six. Both have three identical
columns of weight six and six columns of weight four besides the lows.

For $2\le t\le5$ specify all columns of weight different from four.
By~\eqref{balance} these are $t$ lows and one column of weight $4+j$
for each part $j$ of a partition of $t$. Use every partition.
For each resulting pattern fix its row labels and fill the remaining
columns with a multiset of four-subsets. A \emph{marking} designates
the heavy point $h$ up to automorphisms of the link.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$t$ & Patterns & Fixed-pattern fillings & Links & Markings\\
\midrule
5 & 3,709 & 12 & 6 & 54\\
4 & 6,412 & 656 & 373 & 3,745\\
3 & 1,499 & 21,625 & 8,561 & 104,254\\
2 & 74 & 447,212 & 40,809 & 506,386\\
\bottomrule
\end{tabular}
\end{center}
To construct the catalog we started with the low columns alone.
We added intersecting supports of size at least four in nondecreasing
order of their binary masks, allowing repeats. We identified fillings
under row permutations preserving the multiset of low columns,
then chose one heavy position per orbit of the resulting link's
automorphism group.

The completeness check instead fixes \emph{all} columns of weight
different from four, as in the table. Check the link conditions on each entry and
map it onto its pattern by all weight-preserving column orders and
compatible row bijections. Sort the full columns and keep distinct
images. Two image sets that intersect coincide, by composing the
bijections. The least images of the catalog entries are distinct, and for each pattern the
sum of the image counts equals the number of fillings. Thus the
catalog is exhaustive. On every image the transported markings cover
all fifteen positions, allowing exchanges of identical columns.

\begin{lemma}
Every pair meets at most seven times and every minimum has at most
five low partners.
\end{lemma}
\begin{proof}
Every pair has a minimum endpoint. The catalog gives maximum weight
at most seven, with five columns each of weights three, four and five for
$t=5$. The six-low fillings and~\eqref{balance} for $t\le1$ give the
same bound of seven.

In a six-low link let $K$ consist of the root and its three
weight-six partners. Six blocks contain $K$. At each minimum in $K$
the other members already use six units of~\eqref{balance}. Hence
each such minimum has a six-low link and meets the others only in
the six common blocks.
In both fillings the six outside points appearing twice in the common
blocks form three pairs with identical restrictions to those blocks.
Within each pair the full supports also coincide and have weight four.
Choose one pair by its restriction, which is visible at every minimum
in $K$. Besides its two common meetings it has two further meetings
at each of at least three minima. These blocks each contain just one
member of $K$, giving at least eight meetings, a contradiction.
\end{proof}

Put $Q=\max_{d(x)=10} t(x)$. The sum of pair counts among minima is
$(15\cdot60-66)/2=417<4\binom{15}{2}$, so $1\le Q\le5$.
Choose a minimum $x$ attaining $Q$. We first treat $Q\ge2$.

\newpage
\section{Completing two links}\label{search}
Choose a second point $y$ and write $k=\lambda(x,y)$. The two links
share $k$ rows. Each shared block contains five other points. Set
$C=X_y$ and $S_i=X_i\cap C$ for the fourteen nonroots. List columns
$A_i$ on the $L=d(y)-k$ new rows through $y$. These rows have capacity
six, and the supports $S_i\cup A_i$ must intersect pairwise. The
union here and below uses disjoint row labels.

If $y$ is a minimum, choose its low partners and distribute the
excess in~\eqref{balance}, charging the partner $x$ first. All root
pairs used below have $k\ge5$. For $y=h$ the excess is the number
of lows plus six. If there are $t$ lows at $h$, the cap seven gives
$t+6\le3(15-t)$, so $t\le9$. One may also try all masks satisfying the
current pair bounds and row sums, omitting some of these tests.
Whenever a low pair is fixed, no third point may occur with it more
than twice.

Only the sizes $|S_i|$ and intersections $|S_i\cap S_j|$ are needed
to enumerate the supplemental masks subject to these conditions.
Thus one list can serve several first links with the same ordered
intersection matrix. All tests involving the remaining blocks use
the actual first link. A choice of $y$ among several eligible points
may be fixed once per marking, since any covering supplies a link at
that chosen point.

\subsection{Necessary conditions}
Put $W_i=X_i\cup A_i$. There are $R=23-10-L$ blocks avoiding
both roots. In these blocks point $i$ must occur
$D_i=10+\ind{i=h}-|W_i|$ times. For a pair $ij$ write
$b_{ij}=|W_i\cap W_j|$ and let $m_{ij}$ count nonroots
$z\ne i,j$ with $W_i\cap W_j\cap W_z=\varnothing$.
If $U_{ij}$ is a valid upper bound on $\lambda(i,j)$, the number
$u_{ij}$ of further meetings satisfies
\begin{equation}\label{interval}
\max\{3-b_{ij},\lceil m_{ij}/5\rceil,D_i+D_j-R\}
\le u_{ij}\le\min\{D_i,D_j,U_{ij}-b_{ij}\}.
\end{equation}
Indeed a meeting supplies at most five missing companions, and two
subsets of an $R$-set must intersect in at least the sum of their
sizes minus $R$. Also $\sum_{j\ne i}u_{ij}=6D_i$.

Let $\ell_{ij}$ be the left side of~\eqref{interval}. A minimum
$i$ must satisfy
\[
 (\lambda(x,i)-4)_+ +(\lambda(y,i)-4)_+
 +\sum_{j\ne i}(b_{ij}+\ell_{ij}-4)_+\le Q ,
\]
where $j$ ranges over nonroots. Indeed~\eqref{balance} bounds the
total excess at $i$, and every term is nondecreasing in its pair
count. This tests all forced meetings at a point together.

When several heavy labels are possible, first use $10-|W_i|$ as a
lower bound for $D_i$. A forced count above the pair cap is impossible.
If the minimum degree cannot accommodate the individual demands,
their sum or the forced excess, only the heavy label at that point
can survive. Similarly, an increase of a degree that forces a count
above the cap excludes that heavy label. These tests can use weaker
bounds whenever a label is undecided.

\newpage
\paragraph{Local test.}
Assume a nonroot $p$ is a minimum with $d=10-|W_p|$ remaining
occurrences. For each of the other thirteen nonroots choose a subset
of these $d$ rows of size $u_{pi}$. Each row takes six points.
If $pij$ is missing, the subsets for $i,j$ must intersect. Enforce
the bounds on low counts and excess at $p$, including the roots.
Use~\eqref{interval} or relax it by omitting the other point's degree
constraints. One may also enforce the repeated-companion rule for
low pairs. Every global completion supplies such a local assignment.
Thus failure excludes $p$ as a minimum. We use this test selectively
for $1\le d\le4$.

When the test omits other residual degrees, its data are determined by
$W_p$, its restriction to the rows through $y$, and the multiset
$\{W_p\cap W_i:i\ne p\}$ on the nonroots. The first ten rows are
the rows through $x$. Intersecting two members of the multiset recovers
the corresponding fixed triple support, hence every missing-companion
count. Permuting equal descriptions merely relabels the local problem.
This justifies reusing such answers within a fixed set of bounds.

\subsection{Exhaustion of the remaining rows}\label{residual}
For each surviving marking assign to every nonroot $i$ a subset
$T_i\subseteq\{1,\ldots,R\}$ of size $D_i$. Each label must occur
seven times. For each pair enforce the applicable bounds
on $|T_i\cap T_j|$. For each triple missing from the fixed rows require
\[
                T_i\cap T_j\cap T_z\ne\varnothing .
\]
These conditions can be tested by maintaining the possible subsets
at every unassigned point. After choosing $T_i$, restrict the domain
at $j$ by its pair bounds with $i$. For every previously assigned $z$
with $ijz$ missing, keep only sets meeting $T_i\cap T_z$. Consequently
each missing triple is checked when its last column is assigned.
The exact degree sum is $7R$, so the row capacities force equality
in every row at a complete assignment.

For each minimum keep two counts among its assigned nonroot
partners, the number of low pairs and the total excess above four.
By~\eqref{balance} neither may exceed $Q$. Update both endpoints
when the second column of a pair is assigned. Once either count
reaches $Q$, forbid further contributions to it. This test uses no
bound on the excess at $h$.

The $103{,}532$ direct searches in Sections~5 and~6 include repeated
inputs. Only $R$, the heavy position, the case bounds and the fixed
nonroot columns are needed. This permits a separate certificate check
for every input, described in the Appendix.

\paragraph{Row permutations.}
In each of the supplemental, local and residual searches a full row
cannot be used again. A row with as many vacancies as unassigned
points must be used by every remaining point. Rows equal on assigned
columns are interchangeable. Order each tied group so that the next
column selects an initial segment. This represents every possible
choice up to a permutation preserving the prefix. Induction applies
also to a dynamically chosen column, since domain sizes and the
fixed incidence counts used to choose it are invariant under these
permutations. Reversing the convention or leaving some labels
distinguishable also preserves completeness.

\newpage
\section{Excluding two or more low partners}
\begin{prop}\label{small}
Every minimum has at most one low partner.
\end{prop}
\begin{proof}
We consider $Q=5,4,3,2$ in turn. Within each value of $Q$ the
numbered cases below give the order in which we use the exclusions. A profile lists the multiplicities greater than
four at $x$. When several minima can serve as $y$, one is selected
as in Section~\ref{search}. Write $m$ for a minimum.
A marking always counts an individual position of $h$ in the marked
catalog, even when the computation handles several positions together.
The last column counts marked assignments reaching direct completion.

\medskip\noindent\textbf{Order of exclusions.}
At a fork, $m$ or $h$ identifies the indicated partner of $x$.
Arrows point to case numbers. The right column lists the bounds in force.
For example, in case 6 the sixfold partner is $h$, but we choose the
fivefold partner as the second root.
\par\begingroup\small
\renewcommand{\arraystretch}{1.38}
\[
\begin{array}{@{}l@{\quad}l@{}}
 Q=5 \quad 5^5 \to 1 & \text{All pairs have cap seven.}\\
 Q=4 \quad \text{all profiles}\to 2 & \text{Case 1 gives }Q\le4.\\
 Q=3\ \left\{\begin{array}{@{}l@{}}
 7\ \left\{\begin{array}{@{}l@{}} m\to 3\\ h\to 4\end{array}\right.\\
 (6,5)\ \left\{\begin{array}{@{}l@{}}6\text{ at } m\to 5\\6\text{ at }h\to 6\end{array}\right.\\
 5^3\to 7
 \end{array}\right.
 &
 \begin{array}{@{}l@{}}
 \text{Cases 1--2 give }Q\le3.\\
 \text{Case 3 caps pairs of minima at six.}\\
 \text{Cases 3--4 cap all pairs at six.}\\
 \text{The same cap applies.}\\
 \text{Cases 5--6 bar a sixfold partner at }y.
 \end{array}\\
 Q=2\ \left\{\begin{array}{@{}l@{}}
 6\text{ at }m\to 8\\
 (5,5)\to 9\\
 6\text{ at }h\to 10
 \end{array}\right.
 &
 \begin{array}{@{}l@{}}
 \text{Cases 1--7 give }Q\le2.\\
 \text{Case 8 caps pairs of minima at five.}\\
 \text{Cases 8--9 force } \lambda(p,h)=6 \text{ if } t(p)=2.
 \end{array}
\end{array}
\]
\endgroup
\noindent\textbf{Search counts.}
The two roots share $k$ rows. The last column totals
75,744 assignments across the ten cases.
\begin{center}
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}rrllrrr@{}}
\toprule
Case & $Q$ & Profile & $y$ and $k$ & Markings & Supplements & Direct\\
\midrule
1 & 5 & $5^5$ & $m,5$ & 54 & 1,136 & 0\\
2 & 4 & all & $m,5$--$7$ & 3,745 & 996,829 & 657\\
3 & 3 & $7$ & $m,7$ & 276 & 728 & 21\\
4 & 3 & $7$ & $h,7$ & 39 & 8,116,433 & 14,613\\
5 & 3 & $6,5$ & $m,6$ & 14,728 & 466,945 & 583\\
6 & 3 & $6,5$ & $m,5$ & 1,376 & 22,837,214 & 8,281\\
7 & 3 & $5^3$ & $m,5$ & 87,835 & 60,401,292 & 13,821\\
8 & 2 & $6$ & $m,6$ & 24,101 & 27,758 & 2,183\\
9 & 2 & $5,5$ & $m,5$ & 480,041 & 119,063,218 & 29,486\\
10 & 2 & $6$ & $h,6$ & 2,244 & 47,931,008 & 6,099\\
\bottomrule
\end{tabular}
\end{center}
Supplements are counted once per search input. Cases 7, 8 and 9
group heavy labels, giving 14,292, 2,244 and 77,130 inputs, respectively.
All ten cases give zero completions.

\newpage
\noindent\textbf{Cases 1--3.}
The first three cases use the same test. For $Q\ge4$ choose a minimum
$y$ meeting $x$ at least five times. Such a choice exists since $h$
can contribute at most three units of excess. We choose $y$ to
keep the list of supplements short. Only eligibility matters for
completeness. For $Q=3$ take a
sevenfold minimum partner if one exists. In each case $k-4$ units
of the excess at $y$ are already used. Enumerate its link subject
to the remaining $Q-k+4$ units and test the forced excess at each
nonroot minimum. Apply the local test with pair cap seven wherever
a minimum has one to four rows left. This suffices for $Q=5$.
For the other two rows, complete the surviving assignments directly.

\medskip\noindent\textbf{Cases 4--7.}
At $Q=3$ the partitions of three give the profiles shown.
Any minimum in a sevenfold pair uses three units of excess and
therefore attains $Q$. We may take it as $x$. Thus case 3 excludes
every sevenfold pair of minima. In case 4, where $y=h$, all nonroots
are minima, so their mutual cap is six. After case 4 this cap holds
for every pair.

For profile $(6,5)$ choose the sixfold partner if it is a minimum
(case 5), and otherwise choose the fivefold partner (case 6).
In case 7 choose a minimum $y$ among the three fivefold partners.
If $y$ also had a sixfold partner, these two partners would contribute
$1+2=3$ to~\eqref{balance}. Hence $t(y)=3$ and $y$ itself could serve
as the first root with profile $(6,5)$, already excluded by cases 5
and 6. This is why case 7 can forbid a sixfold partner at $y$.

\medskip\noindent\textbf{Cases 8--9.}
At $Q=2$ a sixfold pair of minima would have both endpoints
attaining $Q$. Case 8 excludes these pairs, leaving cap five between
minima and six at $h$. In profile $5,5$
choose a minimum partner $y$ above four. For two nonroots $i,j$ we
have $\lambda(y,i)+\lambda(y,j)\le9$ since $x$ uses one of the two
units of excess at $y$. Write $o_i=|X_i\setminus C|$ and
$\delta=\ind{h\in\{i,j\}}$. Since $|A_i|=\lambda(y,i)-|S_i|$,
we have $D_i=10+\ind{i=h}-o_i-\lambda(y,i)$. Thus
\[
\begin{aligned}
5+\delta \ge \lambda(i,j)
 &\ge |X_i\cap X_j|+|A_i\cap A_j|+D_i+D_j-8\\
 &= |X_i\cap X_j|+|A_i\cap A_j|+12+\delta\\
 &\qquad -o_i-o_j-\lambda(y,i)-\lambda(y,j)\\
 &\ge |X_i\cap X_j|+3+\delta-o_i-o_j .
\end{aligned}
\]
The last inequality drops the nonnegative $|A_i\cap A_j|$.
Consequently $|X_i\cap X_j|-o_i-o_j>2$ excludes a whole group
regardless of the heavy label. This removes 5,002 inputs representing
549,595,641 further supplements before the reported tests.

\medskip\noindent\textbf{Case 10.}
By cases 8 and 9, every minimum $p$ with $t(p)=2$ must meet $h$
six times. In particular $\lambda(x,h)=6$, leaving five new rows at
$h$. If $p$ is low with $h$, it cannot also be low with $x$, for then
$t(p)=2$. Nor can it meet $x$ more than four times, since $x$ has
used all its excess at $h$. Thus $\lambda(p,x)=4$.

A nonroot meeting $h$ six times likewise has no excess left.
One meeting $h$ five times cannot have another fivefold partner,
by case 9. Hence any nonroot meeting $h$ at least five times meets
every other minimum at most four times. Applying these restrictions
exhausts the last row.
\end{proof}

\newpage
\section{Five meetings between minima}
By Proposition~\ref{small} and~\eqref{balance}, a minimum either meets
everyone four times or has one low partner, one fivefold partner and
thirteen fourfold partners. We use a common enumeration for both
remaining cases.

Let $x$ be a minimum with fivefold partner $y$. Each of the five common
rows has five nonroots. On these rows the fourteen nonempty supports
$S_i$ have weights at most four and total weight 25. Up to permutations
of the rows and columns there are 7,946 possible patterns. For a count
check, take one variable $z$ for the number of columns and five row
variables $u_r$. The coefficient
\[
 [z^{14}u_1^5\cdots u_5^5]\!
 \prod_{\varnothing\ne S\subsetneq\{1,\ldots,5\}}
 \left(1-z\prod_{r\in S}u_r\right)^{-1}=797{,}265
\]
counts multisets on labeled rows. Explicitly permuting the five rows
of the proposed patterns gives disjoint orbits with this total size.

For each pattern try every choice of low neighbor $i$ of $x$ with
$|S_i|\le2$. Indeed $y$ can occur at most twice with the low pair $xi$. Complete this column to size three
and the others to size four on five new rows of capacity six.
Require intersections for all pairs missed by the common rows.
Ordering the new rows as in Section~\ref{search} gives 458,046
extensions. We retain this entire list for Section~7, where $y=h$.
The next exclusion applies only when $y$ is a minimum.
\begin{prop}\label{five}
No two minima meet five times.
\end{prop}
\begin{proof}
If $y$ is a minimum, both ends draw from the same complete list for
a given pattern. The two sets of five new rows can be ordered
independently. For a list of length $n$, try all $n(n+1)/2$ unordered
pairs including identical entries, since exchanging $x,y$ fixes the
nonroot labels. In particular, coincident common columns keep the
same labels on the two sides.

Write $s_i=|S_i|$. Each root meets $i$ at most four times. Thus
$D_i\ge2+s_i$, and the eight remaining rows give
\[
 5\ge\lambda(i,j)\ge |S_i\cap S_j|+s_i+s_j-4 .
\]
This excludes 2,068 patterns before joining. For the remaining
131,478,958 joins, a nonroot low at both roots must be heavy, as
must a nonroot with two forced fivefold partners. The numerical
tests leave 10,701,927 joins. Testing minima locally leaves 17,296
joins with 27,788 possible heavy positions in total. The direct
search of Section~\ref{search} excludes them all.
\end{proof}

\newpage
\section{A partition of six points}
\begin{proof}[Proof of Theorem~\ref{th}]
No minimum can be low with $h$, since its fivefold partner would
then be another minimum, contrary to Proposition~\ref{five}.
The pair counts at $h$ sum to 66. Exactly six are five and nine
are four. Write $A$ for the six fivefold partners of $h$.
Each has a unique low partner, necessarily in $A$. Thus the low
pairs form a perfect matching on $A$. All other pairs of minima
meet four times.

Fix any $x\in A$. Its link $X$ occurs among the 458,046 extensions
of Section~6 with $y=h$, before the test specific to two minima.
Label its low partner 0 and $h$ by 14. Let $B$ be the incidence
matrix on these fifteen neighbors of the thirteen blocks avoiding
$x$. Write $B_i$ for the support of its $i$th column. Then
\[
 |B_i|=6+\ind{i=0},\qquad
 G_{ij}=|B_i\cap B_j|=\lambda(i,j)-|X_i\cap X_j|\quad(i\ne j).
\]
For any three distinct neighbors $i,j,k$, inclusion--exclusion gives
\[
 G_{ij}+G_{ik}+G_{jk}\ \ge\
 5+\ind{0\in\{i,j,k\}}+\ind{X_i\cap X_j\cap X_k=\varnothing}.
\]
Indeed their union in $B$ has size at most thirteen, and a triple
missed by $X$ must occur in $B$.

First use the upper bounds four between minima and five at $h$.
Only 4,233 links pass. For each, try the $3\binom{13}{4}=2,145$
choices of two further matching edges. Each choice fixes $A$ and
all pair counts. Reapplying the inequality leaves 2,671,390 records.
Set $G_{ii}=|B_i|$. Since $G=B^{\mathsf T}B$, its rank modulo
the prime 1009 is at most thirteen. Gaussian elimination leaves
128 records, including repetitions.

For each block $D$ through $x,h$ count $|D\cap A|$. The five
counts in increasing order are $(3,3,3,3,4)$ in 96 records and
$(2,3,3,3,5)$ in 32. Hence each $x\in A$ lies in exactly one
block through $h$ containing at least four points of $A$. The
intersections of these blocks with $A$ therefore partition $A$
into sets of size four or five. A single part contains at most five
points, while two parts would require at least eight. This is impossible.
\end{proof}

\paragraph{A second obstruction.}
The final 128 records also admit a local check. Use the stored order
of the fifteen neighbors, numbered from 0 to 14, and set
$I=\{0,\ldots,14\}\setminus\{1,10\}$. If $B$ existed, its restriction
$B_I$ to those columns would be a square integer matrix, so
\[
           \det G[I,I]=\det(B_I^{\mathsf T}B_I)=(\det B_I)^2.
\]
In each of the 128 records the same principal minor is $931{,}392$.
This is $2$ modulo $5$, whereas squares modulo $5$ are $0,1,4$.
Supplement A gives the exact calculation. This check uses the same
rank survivors as the partition proof.

\newpage
\section*{Appendix. Checking the computation}
\addcontentsline{toc}{section}{Appendix. Checking the computation}
The two supplements share a single Zenodo record~\cite{supplements}.
Supplement A regenerates the enumerations and direct searches.
Supplement B uses eight tables from A to check all $103{,}532$
residual exclusions of Section~\ref{residual}.

\paragraph{Encoding.}
The Boolean variable $z_{ir}$ records whether $r\in T_i$. Impose the
column sizes $D_i$, row sizes seven, pair bounds~\eqref{interval} and
limits on low pairs and excess at each nonroot minimum. Each missing triple
needs a row containing all three points. A completion supplies the
witness rows and partial sums in the counting constraints. Sorting its
rows in decreasing lexicographic order, with ties allowed, satisfies
the symmetry clauses. Thus a completion satisfies the formula.

\paragraph{Transferring exclusions.}
We select $17{,}407$ representatives from the $75{,}744$ inputs of
Section~5 and $27{,}788$ of Section~6.
For each remaining input ($86{,}125$ in all), check permutations $P$ of the nonroots
and $\sigma$ of the fixed rows with $\sigma(W_i)=W'_{P(i)}$ for every
$i$, preserving the case, $R$ and heavy designation. Only nonroot
incidences enter the residual tests, so $\sigma$ need not distinguish
the roots. Relabeling by $P$ and sorting again would complete the
representative.

\paragraph{Proof checking.}
Two encoders agree on all $17{,}407$ formulas in conjunctive normal
form. Each stored trace yields an LRAT proof~\cite{lrat}. Negating each
new clause leads by unit propagation on earlier clauses to a contradiction,
so every clause follows, including the final empty clause. Both the local
checker and LRAT-TRIM accept every proof. Supplement A separately
checks the enumeration, screening and rank calculation.

\par\medskip\noindent{\small
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
 & Versioned supplement & Manifest identifier\\
\midrule
A & \texttt{C1673-v1.0-enumeration.zip} & \texttt{32e022a1163f95a9}\\
B & \texttt{C1673-v1.0-certificates.zip} & \texttt{33161164a288569a}\\
\bottomrule
\end{tabular*}\par
\smallskip\noindent
Identifiers give the first 16 hex digits of the SHA-256 digest
of \texttt{verification/SHA256SUMS} in A and \texttt{SHA256SUMS} in B.\par}

\medskip\noindent{\small\textbf{Use of AI.}
ChatGPT contributed to the mathematical arguments and case reductions,
wrote verification code, ran computational tests and helped draft and
revise the manuscript. Claude assisted in checking the arguments and
selected computations.\par}

\end{document}